\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr,listings}
\definecolor{ink}{HTML}{163955}
\definecolor{sea}{HTML}{086B68}
\usepackage[colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,pdfauthor={Yu Masumoto},pdftitle={A lower bound for Lehmer numbers divisible by three}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Li}{Li}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\ptitle}[2]{\section*{\color{ink}#1\quad #2}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{sea}\textsc{Computational number theory}\hfill AI-assisted preprint}
\par\bigskip
\noindent{\huge\bfseries\color{ink} A lower bound for Lehmer numbers\\[3pt] divisible by three\par}
\medskip
\noindent\textbf{Yu Masumoto}\hfill\small\href{https://orcid.org/0009-0009-2981-0852}{ORCID 0009-0009-2981-0852}\par\normalsize
\noindent{\small 30 December 2026 \enspace$\cdot$\enspace AI-assisted preprint; no human verification}\par\medskip
\noindent\textbf{Abstract.} A prime factor $q$ of a Lehmer number forbids every other prime
factor congruent to $1\bmod q$. We track this restriction on two disjoint
ranges. Among primes up to $10^8$ it gives edges in a graph. Beyond $10^8$ it
removes an arithmetic progression. We transfer the resulting reduction in
the upper bound for the tail to the weight of $q$, so the reduction is earned
only if $q$ is selected. An integer certificate and explicit estimates for primes in
arithmetic progressions yield the following result.
\begin{theorem}\label{main}
Let $n$ be a positive composite integer with $3\mid n$ and $\varphi(n)\mid n-1$.
Then the number of distinct prime factors satisfies
\[
 \boxed{\omega(n)\ge 53\,000\,000\,000\,000\,002.}
\]
\end{theorem}
\noindent No further restriction on the quotient is imposed. We also obtain
$n>10^{985\,289\,244\,273\,833\,431}$ (Section 7). These are necessary conditions.
The existence of a composite solution remains open.

\ptitle{1}{From divisibility to a product}
Since $\gcd(n,\varphi(n))=1$, $n$ is odd and squarefree. Indeed $\varphi(n)$
is even for $n>2$, and $p^2\mid n$ would imply $p\mid\varphi(n)$.
Likewise $q\nmid p-1$ for any distinct prime divisors $p,q$ of $n$.
Write $T$ for the prime divisors other than $3$. Every $p\in T$ is $5\bmod 6$,
so $\varphi(n)=2\prod_{p\in T}(p-1)\equiv2\bmod3$.
The integer $k=(n-1)/\varphi(n)$ exceeds $1$ by compositeness and is
$1\bmod3$. Hence $k\ge4$ and
\begin{equation}\label{target}
 \prod_{p\in T}\frac p{p-1}=\frac23\left(k+\frac1{\varphi(n)}\right)>\frac83 .
\end{equation}
Join two candidate primes by an edge when the smaller divides the larger minus
one. Then $T$ is independent. We prove that no such set with
$|T|\le M=53\,000\,000\,000\,000\,000$ reaches \eqref{target}.
All logarithms are natural unless a base is displayed.

\subhead{Example}
The primes $7\,487$ and $300\,004\,997$ are both $1\bmod197$.
Selecting 197 rules out the first by an edge and the second by a tail
restriction. Yet the second prime is compatible with every prime in
the limiting initial selection of Section 6. Discarding it just because
197 is available would count a saving we might never earn.

\newpage
\ptitle{1.1}{Comparison and proof strategy}
All four entries below concern positive composite $n$ satisfying
$3\mid n$ and $\varphi(n)\mid n-1$. We quote the results as reported.
The comparisons play no part in the proof.
\begin{center}\small
\begin{tabular}{lr}
\toprule
Source & Reported bound for $\omega(n)$\\
\midrule
Burcsi, Czirbusz and Farkas \cite[Table 1]{BCF}&$\ge 40\,000\,000$\\
Bhattacharjee \cite[Theorem 1.1]{B}&$>10^9$\\
Sulaiman \cite[Theorem 5, Table 1]{S}&$\ge4\,763\,097\,946$\\
Bhattacharjee, Bhattacharya and Demetriades \cite[Theorem 1(i)]{BBD}&$\ge10^{10}+2$\\
\bottomrule
\end{tabular}
\end{center}
The last two comparisons use version 1.3 and version 2, respectively.
Sulaiman obtains the numerical bound by applying the relaxation of
Theorem 5 in Section 3. In \cite{BBD} the integer result for $n-1$ is
distinct from the positive-characteristic theorem and from the $n+1$ case.

\subhead{What is being combined}
Relaxing restrictions beyond an initial segment goes back at least to
\cite{BCF}. Independent-set searches appear in \cite{B,BBD}, and grouping
primes by forbidden congruences appears in \cite{S,BBD}. For a sieve
approach to self-repulsive sets of primes see \cite[Theorem 5]{Y}.
The feature we investigate is a bound valid simultaneously for every
completion of the initial choice. Each undecided prime earns a reduction
only upon selection. We check the total reduction against the capacity
of that same vertex. We make no claim of priority for this combination.

\subhead{Where each estimate enters}
Choose the prime divisors up to 181. The remaining choices below $10^8$
form an independent set. On most branches an allocation on edges suffices.
On 26 branches we partition the graph into stars and reduce centre
weights using two contributions.
\begin{enumerate}
\item Up to $10^{10}$ each eligible prime above $10^8$ contributes a
rounded mass. At most one centre may claim it (Section 2).
\item Above the splitting point, a signed quadratic estimate charges the
overlap of two restrictions to the later prime (Sections 3 and 4).
\end{enumerate}
Both estimates refer to the same choice of divisors. Section 5 combines
them. Section 6 gives a first size bound. Section 7 then exploits the
specific divisors forced on the branch with the largest upper bound.

\subhead{Why uniqueness matters}
On mask 674973 the prime $100\,082\,699$ is eligible and is $1$ modulo
both 197 and 389. Both are centres. Charging the whole mass to each would
remove it twice if both were selected. We assign it only to 197.

\newpage
\ptitle{2}{What has to be counted}
Put $L=10^{12}$, $B=10^8$, $U=58\cdot10^{17}$ and
$\lambda=1+1/B$. Weights are expressed in units of $1/L$ unless otherwise stated. Split $T$ into
\[
 S=T\cap[5,181],\qquad F=T\cap(181,B],\qquad T\cap(B,\infty).
\]
There are only 21 possible primes in the first range. For fixed $S$, let $V$
be the primes $5\bmod6$ in $(181,B]$ which have no neighbour in $S$.
Thus $F\subseteq V$, but we do not know which members of $V$ occur.
For $B\le t\le U$ define $N(t)=|T\cap(B,t]|$.
\begin{lemma}\label{tail}
Under $|T|\le M$ the contribution of the last range satisfies
\[
 L\sum_{\substack{p\in T\\p>B}}\log\frac p{p-1}
 \le \lambda\left(\frac{LM}{U}+L\int_B^U N(t)\frac{\dd t}{t^2}\right).
\]
\end{lemma}
\begin{proof}
For $p>B$, $\log(p/(p-1))\le1/(p-1)\le\lambda/p$.
For $B<p\le U$, $1/p=1/U+\int_p^U t^{-2}\dd t$, and $1/p<1/U$ for $p>U$.
Sum over the tail, using at most $M$ copies of $1/U$.
\end{proof}

\subhead{A finite sum and nine intervals}
Set $X=10^{10}$ and $D_*=10^{16}$. For each prime $r$ in $(B,X]$
with $r\equiv5\bmod6$ and no neighbour in $S$, put
$u_r=\ceil{D_*/r}-\lfloor D_*/X\rfloor$.
Write $A_0=\ceil{\sum_r u_r/10^4}$. On ordinary masks leave all weights
unassigned. On refined masks take the centres of Section 5, whose
construction depends only on $V$. Assign $u_r$ once to the least such
centre $q\le617$ dividing $r-1$, if any. Put $\alpha_q$ equal to the
floor of the total assigned to $q$ divided by $10^4$, or zero if empty.
Then
\[
 L\int_B^X N(t)\frac{\dd t}{t^2}
 =L\sum_{r\in T\cap(B,X]}(1/r-1/X)
 \le A_0-\sum_{q\in F}\alpha_q .
\]
Indeed, each term is bounded by $u_r/10^4$. From that same rounded total
we may delete every bin whose centre belongs to $F$, since all its
primes are absent. The bins are disjoint. Rounding up the total and down
the deleted amounts preserves the bound.

For the remaining integral we use consecutive endpoints
\begin{align*}
 &X,\ 3\cdot10^{10},\ 10^{11},\\
 &10^{12},\ 10^{13},\ 4\cdot10^{13},\ 10^{15},\ 10^{16},\ 10^{17},\ U .
\end{align*}
Each interval $[a,b]$ can use different restrictions. It always bounds the
same count starting at $B$, even when $a>B$.

\subhead{Signed intersection bounds}
Let $\mathcal P$ be the 58 primes $5\bmod6$ up to 617. For
$J\subseteq\mathcal P$, let $\pi_J(t)$ count primes at most $t$ which are
$2\bmod3$ and $1\bmod q$ for all $q\in J$. Put $d=\prod_{q\in J}q$,
$m=3d$, $\sigma_J=(-1)^{|J|}$. By the Chinese remainder theorem this is one
reduced class modulo $m$, with $\varphi(m)=2\prod_{q\in J}(q-1)$.
For each interval we construct integers
\begin{equation}\label{price}
 c_J\ \ge\ \sigma_J L\int_a^b\big(\pi_J(t)-\pi_J(B)\big)\frac{\dd t}{t^2}.
\end{equation}
We use the empty set, every singleton and pair, and precisely the triples
containing $5$ with $m\le10^5$. These give $1+58+1653+173=1885$ rows.
Section 4 constructs \eqref{price}. For now, only its direction matters.

\subhead{Why use an upper bound with a negative sign?}
To remove a forbidden class safely we need a lower bound for its size.
Bounding the signed expression in \eqref{price} from above incorporates
that reversal before rounding. Pairwise intersections restore what may
have been removed twice.

\newpage
\ptitle{3}{Transferring a saving to a finite vertex}
Fix one interval and suppress its index. Take $A\subseteq S$. Further
candidates may be drawn from $V\cap\mathcal P$. For distinct $p,q$ put
\[
 b_{pq}=c_{\{p,q\}}+
 \begin{cases}
 \min(0,c_{\{5,p,q\}}),&5\in A,\ p,q>5,\ 15pq\le10^5,\\
 0,&\text{otherwise}.
 \end{cases}
\]
These numbers are nonnegative. The signed triple bound is at least the
negative of the actual pair integral by containment, and the pair bound is
at least that integral. For $D$ with $D\cap S=A$ write
\[
 P(D)=c_\varnothing+\sum_{q\in D}c_{\{q\}}+
                  \sum_{\{p,q\}\subseteq D}b_{pq}.
\]
\begin{lemma}\label{anchor}
If $D=A\cup D_1$ with $D_1\subseteq F\cap\mathcal P$, then
$L\int_a^b N(t)t^{-2}\dd t\le P(D)$.
\end{lemma}
\begin{proof}
For a candidate tail prime, let $r$ count the conditions $p\equiv1\bmod q$
it meets for $q\in D$. Membership in $T$ implies $r=0$.
The polynomial $1-r+\binom r2$ is 1 at zero and equals
$\binom{r-1}2$ for $r\ge1$. Subtract one for each satisfied triple used in
the correction. Every such triple contains $5$. Thus if the condition at
$5$ holds, at most $\binom{r-1}2$ units are subtracted. Otherwise none
are subtracted. This majorizes the indicator of $r=0$. Sum over primes
in $(B,t]$, integrate and use \eqref{price} for each included term.
\end{proof}
\begin{lemma}[Conditional reduction]\label{transfer}
List optional primes $q\in V\cap\mathcal P$ in increasing order. Starting with
$Q=\varnothing$, append $q$ precisely when
\[
 -d_q=c_{\{q\}}+\sum_{p\in A\cup Q}b_{pq}<0.
\]
Set $d_q=0$ for skipped primes. Then
\[
 L\int_a^b N(t)\frac{\dd t}{t^2}\ \le\ P(A)-\sum_{q\in F\cap Q}d_q.
\]
\end{lemma}
\begin{proof}
Let $x_q\in\{0,1\}$ indicate $q\in F$. Expanding the two quadratic sums gives
\[
 P(A)-\sum_{q\in Q}d_q x_q-P(A\cup(Q\cap F))
   =\sum_{\substack{p,q\in Q\\p<q}} b_{pq}(1-x_p)x_q\ge0.
\]
Apply Lemma~\ref{anchor}. In particular an absent $q$ earns no reduction.
\end{proof}
\noindent The ordering charges each overlap to its later endpoint. If the earlier
endpoint is absent we have allowed too much overlap, which is safe.
Let $R=A_0+\sum P(A)$ and $\Delta_q=\alpha_q+\sum d_q$, where both
sums run over the nine intervals and missing entries are zero. Since $\lambda\ge1$,
the tail is bounded by $\lambda(LM/U+R)-\sum_{q\in F}\Delta_q$.

\newpage
\ptitle{4}{A reproducible table of signed bounds}
Use $\Li(t)=\int_2^t\dd u/\log u$ as in \cite[(1.4)]{BMOR}.
For $3\le m\le10^5$, put $\gamma_m=1/840$ for $m\le10^4$ and
$\gamma_m=1/160$ otherwise. By Bennett, Martin, O'Bryant and
Rechnitzer \cite[Theorem 1.3, (1.10)--(1.13)]{BMOR}, for $t\ge8\cdot10^9$,
\[
 \left|\pi_J(t)-\Li(t)/\varphi(m)\right|
 \le\gamma_m t/\log^2 t .
\]
Every analytic interval starts at or above $X$. The endpoint counts at
$B$ come from the sieve. No short-range error estimate is required.

\subhead{Integration}
Let $G(t)=\log\log t-\Li(t)/t$ and $C=(G(b)-G(a))/\varphi(m)$.
Since $G'(t)=\Li(t)/t^2$, the integrated error bound is
$E=\gamma_m(1/\log a-1/\log b)$ on the long range.

\subhead{A second bound for positive terms}
Montgomery and Vaughan \cite[Theorem 2, (1.10)]{MV} give
$\pi_J(x+y)-\pi_J(x)<2y/(\varphi(m)\log(y/m))$ for $x>0$ and $y>m$.
Use $x=1,y=t$ and $\pi_J(t)\le\pi_J(1+t)$.
Here $m\le1\,108\,749<B$. Dividing by $t^2$ and integrating gives
\[
 H=\frac{2}{\varphi(m)}\log\frac{\log(b/m)}{\log(a/m)}.
\]
For $m\le10^5$ take $v=\min(C+E,H)$ for positive terms and
$v=\min(0,E-C)$ for negative ones. For $m>10^5$ only positive pairs occur,
so take $v=H$. Finally set
\begin{equation}\label{round}
 c_J=\ceil{Lv}+\ceil{-\sigma_J L\pi_J(B)\frac{b-a}{ab}}.
\end{equation}
Both ceilings are upward, including for negative inputs. The second corrects
the lower counting endpoint exactly once. To count $\pi_J(B)$ we sieve the
odd class $1\bmod d$, $5\bmod6$ modulo $6d$, adding 2 as a prime only for
$J=\varnothing$. The analytic modulus is $3d$ throughout.

\subhead{Implementing the finite sum}
For each prime $r\in(B,X]$ with $r\equiv5\bmod6$ record the 58 bits
$[q\mid r-1]$ for $q\in\mathcal P$. The first 21 bits form a mask $I_r$.
Aggregate $u_r$ by this mask, then sum over submasks of the complement
of $S$. This gives the numerator used in $A_0$. For a refined mask, retain
the full bit pattern. Among patterns with $I_r\cap S=\varnothing$,
intersect the last 37 bits with the centre set and assign to the lowest
set bit, if present. This operation uses the graph before any deductions.
One implementation sieves $6j+5$, another sieves odd integers.
They agree on the rounded sums for every mask and on all centre assignments.

\subhead{A check on the split}
A prime $B<r\le X$ contributes $1/r-1/X$ to the first integral
and $1/X-1/U$ to the second, before scaling. Each term accounts for
a different part of the same reciprocal. Subtracting $\pi_J(X)$ in place
of $\pi_J(B)$ would lose the second part. A prime above $U$ is covered
entirely by the cardinality term.

\newpage
\ptitle{5}{The finite graph and the certificate}
For every candidate $p\le B$ let $W_p$ bound $L\log(p/(p-1))$ from above.
Use the trapezoidal rule on $L\int_{p-1}^p\dd t/t$, valid by convexity.
For $p\le181$ divide into 4096 equal pieces and round each combined node
contribution up (half weights at the two endpoints). Otherwise take
$W_p=\ceil{L(2p-1)/(2p(p-1))}$. Put $w=\sum_{p\in S}W_p$.
By Section 3 it remains to bound $\sum_{q\in F}(W_q-\Delta_q)$ by an integer $h$.

\subhead{Enumeration}
The bits of a mask are indexed from zero by the first 21 primes in
$\mathcal P$ in increasing order. Test all $2^{21}$ masks and discard
exactly those with an internal edge. Of the $118\,152$ independent masks,
26 listed in \texttt{finite.cpp} receive a sharper treatment. This choice
does not exclude any case.

\subhead{Ordinary masks}
Take $A=S$ and $Q=\varnothing$ on every interval. On the entire graph
above 181 allocate nonnegative amounts to edges with incident sum at most
$W_p$ at vertex $p$. Process larger endpoints in decreasing order, breaking
ties by decreasing smaller endpoint. Allocate the smaller residual capacity.
Keep only edges with both ends in $V$. Every such edge has an endpoint
in $V\setminus F$ by independence. Hence their total allocation is at most
$\sum_{p\in V\setminus F}W_p$. Subtracting the allocation from
$\sum_{p\in V}W_p$ gives $h$. To filter edges, store the union of the two
masks of small neighbours and require it to be disjoint from $S$.
The edges $q<p$ are precisely the candidate pairs $p=1+(2+6j)q$ for
integers $j\ge0$, since $p,q\equiv5\bmod6$.

\subhead{Refined masks}
On each interval start with $A=S$. Visit its members in descending order,
keeping 5 if present, deleting each other member if and only if $P(A)$ strictly
decreases. Then use Lemma~\ref{transfer} on the 37 possible
primes above 181, skipping those outside $V$.
Partition $V$ by taking the least unassigned vertex as a centre and assigning
all its unassigned neighbours as leaves. Repeat until exhausted.
The verifier checks $W_q-\Delta_q\ge0$ and, for each centre $p$,
\[
 W_p-\Delta_p\ \ge\ \sum_{q\text{ leaf of }p} W_q .
\]
An independent set either takes the centre alone in this group or takes
only leaves. Thus $h=\sum_{p\text{ centre}}(W_p-\Delta_p)$ suffices.

\begin{proof}[Conclusion of Theorem~\ref{main}]
Write $t=|T|$. Lemma~\ref{tail} holds with $t$ in place of $M$, so
the scaled logarithm of the product is at most $w+h+\lambda(Lt/U+R)$.
Under $t\le M$ the scaled logarithm in \eqref{target} is bounded above by
\begin{equation}\label{final}
 Z=w+h+\ceil{\frac{B+1}{B}\left(\ceil{\frac{LM}{U}}+R\right)} .
\end{equation}
The certificate of Section 6 gives $\max Z=980\,742\,929\,965<
980\,829\,253\,010<L\log(8/3)$. This contradicts \eqref{target}.
Hence $|T|\ge M+1$, and counting 3 yields $\omega(n)\ge M+2$.
\end{proof}

\newpage
\ptitle{6}{Verification and a first size bound}
The accompanying verifier reconstructs all entries from integers. The sieve
finds $2\,880\,915$ vertices above 181 and $1\,802\,087$ edges.
We sieve $224\,648\,450$ primes congruent to $5\bmod6$ in $(B,X]$
before filtering by $S$. Of the $16\,965$ signed cells, $7\,938$ admit
the BMOR bound and $9\,027$ use only Montgomery--Vaughan.
The largest modulus used with BMOR is $99\,849$.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Rule & Masks & Maximizing mask & Maximum $Z$\\
\midrule
Ordinary &118,126&149661&980,742,929,965\\
Refined &26&674973&980,468,341,867\\
\bottomrule
\end{tabular}
\end{center}
The limiting mask is ordinary, with $S=\{5,17,23,29,53,89,113,149\}$.
Here $w=409\,282\,001\,879$, $h=304\,037\,602\,213$,
$A_0=55\,045\,710\,860$ and $R=258\,285\,392\,163$.
The final ceiling is $267\,423\,325\,873$.
For the largest refined mask, 674973, the initial centre sum is
$292\,887\,999\,621$. The analytic debit is $865\,908\,718$
and the finite assignment contributes $2\,923\,324\,568$.
Omitting the latter gives $983\,391\,666\,435$ on this mask.

\subhead{Slack}
The least unused capacity among the tested centres up to 617 after both
deductions is $102\,461\,600$ at 509 on mask 280733.

\subhead{Outward rounding}
The program \texttt{enclosure.py} uses closed intervals with denominator
$2^{200}$ and integer square roots. For $r=t^{1/512}$, $z=(r-1)/(r+1)$
it verifies $0\le z\le1/20$. In $\log t=1024\operatorname{atanh} z$,
truncate the series for $\operatorname{atanh}$ after degree 39 and add
$400/(399\cdot41\cdot20^{41})$ to its upper endpoint before scaling.
Writing $E_+(s)=\sum_{j\ge1}s^j/(j\,j!)$, integration after $u=e^s$ gives
\[
 \Li(t)=\log(\log t/\log2)+E_+(\log t)-E_+(\log2).
\]
For $0<s<44$ the tail after 196 terms is at most twice term 197.
Minima use the minima of the respective endpoints. For each first ceiling
in \eqref{round}, both endpoints give the same integer. The second is
rational. The same logarithm routine gives $\log(8/3)>0.9808292530117$.

\begin{corollary}
The integer $n$ in Theorem~\ref{main} has at least
$964\,728\,737\,512\,003\,567$ decimal digits.
\end{corollary}
\begin{proof}
Put $K=M+1$, $Y=4\,442\,499\,718\,026\,765\,299$, $H_0=8\cdot10^9$.
For any $K$ primes in $T$, replacing each by its minimum with $Y$ gives
$\log n\ge\log3+K\log Y-\int_2^Y\pi_\varnothing(t)\dd t/t$.
Below $H_0$ use $\pi_\varnothing(t)\le t$. Above it, the long BMOR
estimate with modulus 3 has upper integrand with primitive
\[
 J(t)=\tfrac12(\Li(t)\log t-t)+(\Li(t)-t/\log t)/840.
\]
The two supplied size checks give
$(\log3+K\log Y-H_0-J(Y)+J(H_0))/\log10
>964\,728\,737\,512\,003\,566.70$. Take the integer part and add one.
\end{proof}

\newpage
\ptitle{7}{A stronger size bound by separating one mask}
\begin{corollary}\label{size}
Under the hypotheses of Theorem~\ref{main}, $n$ has at least
\[
 \boxed{985\,289\,244\,273\,833\,432\text{ decimal digits}.}
\]
\end{corollary}
\begin{proof}
Write $t=|T|$. The entries $w,h,R$ do not depend on the cardinality cap.
Split the masks into C (149661) and D (all others).

\subhead{Cardinality on C}
Apply Lemma~\ref{tail} with $t$ in place of $M$. Before taking either
final ceiling, \eqref{target} gives $L\log(8/3)<w+h+\lambda(Lt/U+R)$.
Thus
\[
 t>\left(\frac{L\log(8/3)-w-h}{\lambda}-R\right)\frac UL
 \in (K_C-0.421111,K_C-0.421110),
\]
where $K_C=53\,500\,673\,673\,452\,692$. In particular $t\ge K_C$.
This uses the real inequality preceding \eqref{final}.

\subhead{Cardinality on D}
Re-evaluate \eqref{final} at $M'=54\,500\,000\,000\,000\,000$ on the
other $118\,151$ masks. The maximum is $980\,820\,735\,514$ on mask
656541, below the comparison threshold by $8\,517\,496$.
Thus $t\ge K_D=M'+1$.

\subhead{Counting primes}
For $x\ge H_0=8\cdot10^9$, bound $|T\cap[2,x]|$ by
$Q(x)=a\Li(x)+bx/\log^2 x$. On D take $(a,b)=(1/2,1/840)$.
On C use the eight primes of $S$ in Section 6. From the full class
$2\bmod3$ subtract the eight single intersections, add all 28 pairs,
then subtract the triples
\[
 (5,17,23),\quad (5,17,29),\quad (5,17,53),\quad (5,23,29).
\]
The pointwise argument of Lemma~\ref{anchor} applies since all four contain
5. There is no subtraction at $B$ here. The 41 moduli are at most
$50\,511$, ten exceeding $10^4$. Applying Theorem 1.3 of \cite{BMOR}
at every $x\ge H_0$, even beyond $U$, gives
\[
 a=\sum_J\frac{(-1)^{|J|}}{\varphi(3\prod_{p\in J}p)}
 =\frac{452403173}{1460146688},\qquad
 b=\frac{31}{840}+\frac{10}{160}=\frac{167}{1680}.
\]
With $J(x)=a(\Li(x)\log x-x)+b(\Li(x)-x/\log x)$ we have $J'=Q/x$.
As in Section 6, $\log_{10} n\ge f(Y)=(\log3+K\log Y-H_0-J(Y)+J(H_0))/\log10$.
The choices of $Y$ lie just below the solutions of $Q(Y)=K$, since
$f'(Y)=(K-Q(Y))/(Y\log10)$. For the lower bound it suffices to evaluate
$f$ once per row, using the indicated $K$. The enclosures give
\begin{center}\small
\begin{tabular}{crr}\toprule
Case & $Y$ & Strict lower bound for $f(Y)$\\\midrule
C & $7\,269\,939\,214\,915\,120\,580$ & $985\,289\,244\,273\,833\,431.85$\\
D & $4\,571\,349\,241\,177\,210\,033$ & $992\,709\,534\,713\,244\,990.48$\\
\bottomrule\end{tabular}
\end{center}
Take the smaller integer part and add one.
\end{proof}

\newpage
\ptitle{8}{Reproduction and scope}
Reconstruct the verifier from the source package as described in Appendix A. Use Linux, Python 3.12 with
\texttt{python-flint} 0.9.0, GNU coreutils, Bash and a C++20 compiler
with signed 128-bit integers and the undefined-behaviour sanitizer.
Run in the directory containing \texttt{reproduce.sh}.
\begin{verbatim}
sha256sum -c SHA256SUMS
bash reproduce.sh
\end{verbatim}
The script verifies its inputs, reconstructs both sieves and compares
the resulting tables with the reference hashes. The independent check
uses four residue classes modulo 30 on $(B,X]$ and separate logarithm
enclosures. The final message is \texttt{REPRODUCTION PASS}.

\subhead{Reading the output}
In the printed working directory, \texttt{cert53} lists the mask,
$w,h,A_0,R-A_0$, the two centre deductions (finite, analytic), and $Z$
at $M$. The older \texttt{rows10000000000-1} uses a smaller cap in its
last column. The new $Z$ exceeds that column by exactly $2\,000\,000\,020$
on each row. The script recomputes $Z$ directly. See \texttt{cell53} for
the interval endpoints, $d$ and $c_J$. The files \texttt{rows.py} and
\texttt{digits.py} check the case split in Section 7. The independent
\texttt{extra.py} uses the newly generated certificate.

\subhead{Status and disclosure}
The comparison in Section 6 has an integer margin of $86\,323\,045$.
The argument relies on published estimates and computer arithmetic.
OpenAI Codex agents developed the argument, wrote the draft and code,
and ran separate computational checks. The named author approved submission; he has not reviewed
the reasoning or confirmed understanding. No human verification, peer review
or complete Lean formalization is claimed. The manuscript licence is specified in the repository record.
No claim of optimality is made.

\subhead{Inputs to the numerical argument}
The proof uses the estimates of \cite{BMOR,MV}. In particular, it does
not require the short-range numerical estimate in Appendix A.3 of
\cite{BMOR}. The archive retains comparison runs for earlier cutoffs.
Only the run with $X=10^{10}$ supplies the certificate here.

\subhead{Independent checks}
The additional verifier constructs a sorted edge list, checks each
vertex capacity and evaluates the ordinary masks by inclusion--exclusion.
It tests all 256 hit patterns for the eight primes of case C, computes
the two rational coefficients, and encloses the size expressions by
integer and rational arithmetic with outward bounds on logarithms.
This cross-check shares the published analytic inputs.

\clearpage\section*{Appendix A. Reproduction source listings}
\noindent The downloadable source bundle accompanies this preprint. The ancillary directory contains the original supported Python scripts and data, including actual run logs. Copy the contents of \texttt{anc/supplement/} into a working directory named \texttt{supplement}. For the five files in \texttt{supplement/logs/} whose original names had no extension, remove the appended \texttt{.log} suffix. Copy the literal text between each matching \texttt{lstlisting} pair in the source file \texttt{reproduction-listings.tex} to the indicated relative path, preserving bytes and final newlines; these listings document the native C++ and shell source, README and checksums without executing them. Then follow the reproduction steps in Section 8. The original README and recorded files reflect their private preparation stage; rights for the released files are specified by the public repository record. No human verification is claimed.
\lstset{basicstyle=\ttfamily\scriptsize,breaklines=true,breakatwhitespace=false,columns=fixed,keepspaces=true,showstringspaces=false,upquote=true,literate={,}{{,\allowbreak}}1 {φ}{{$\varphi$}}1 {“}{{``}}1 {”}{{\textquotesingle\textquotesingle}}1 {−}{{-}}1 {’}{{\textquotesingle}}1}
\subsection*{\texttt{\detokenize{supplement/CODE.sha256}}}
\begin{lstlisting}
3059bedca5d9841e8af03595e9208473cb9b18954d1cf2952acc0d73b7f7d006  ./audit/cert.log
015bf4964d0cf2f557d7b45631c4fa0133d54fdceb863090acf6e84e04ed5b50  ./audit/check.log
ea408c3ea5039121e08cec1f878f944e4df784836a8c9691afa1253298d96867  ./audit/check.py
c883ac3a90ccb06f1e7a004fc2fa0bdd9b7f6a1e6ca073c737f05fa839c64365  ./audit/compare.log
a87353993dfef57a51e6413dae992bd2a2f334f85dfd91a1b4abdd00f0495b80  ./audit/compare.py
dcc746dcb7827425564ede5bf24c58139e565bf249539c18ca2633018d7ca50f  ./audit/extra.py
088fba714b8fedb42f768b86dd465733046e7ddf0b017cec7d1acd4bdce0be64  ./audit/finitecheck.cpp
f9424cfb16cea6ff8106c53503bfce03b12c820d67370628ebcabe9f76cf1156  ./audit/finitecheck.log
c311de000b11e85e0842897a97c85eebda982a49e778c8170a79ec11d8ceebf4  ./audit/opt.log
6c79a8b9250bec00b63491316b73d266b36081afa7f85fef985f25d6d35bc1c0  ./audit/size.log
2da0eef910808f7c1fe058b41ba8a63d605709fe0a544d86f70df98822d7d8b2  ./audit/tables.sha256
4fc599a3f0074cf8090ada9193bcf24cf81b7bf675e8aa00be380b4708b91dd2  ./audit/wheel.cpp
8e30035a9a2fd8f419047296d936f030587049890ba656fcb7ae84798e2fc804  ./audit/wheel.log
0f889fdbb0f11b38027737084187f8bfba14dcdda72a5787747650c38cbdb294  ./audit/witness.log
c6c056f4296e09d5769a33ca31f7527600436b23e08e1c6f2398c5baf04e7c55  ./audit/witness.py
21d72a741aaca36a8b03ef060a4bbcd4d446b7cf0440eb8f3ef7a0bc751fd6fb  ./balls.py
78f3166f0278250e65f2591c33810c76ccb7ad606a4273e9a5da016c6abe1942  ./challenges.py
c6f0b3fb972f86df7a60a4509f997c616db3735f97ce3c190ab0636e41c0b6ce  ./digits.py
77ce60bd53f8a5f13e8d20ac9830136512fe3a5b4d0e7b23b622abf116c4a3dc  ./ledger.py
b16d3d33202e4cbb4a3a9ce336ed74a71ac89f6ff8cb428e7bf471daa1768c85  ./logs/balls
8072bea490584d5b47dcc00e7c6018c33c9de7dee17d360678cfe9e10e7e54a9  ./logs/challenges
b87e52b688240bf7a9d82e5d2a73bdc7130d2953054055821502df7ecf841b8e  ./logs/digits
3e32af07796651b0745a2b5a5bc63222a241bb2f491da7db98572be071baee20  ./logs/ledger
e19451b9458eb90fa31141a9ba0538ff4e0e5d7dc36231b736255afaec467ce3  ./logs/rows
a01ade4b7314e3b7e61b1d3d3ad847b163602ab448180b4bc61cd73a8e64433b  ./reproduce.sh
daa75e32e466266d20aa12a1d73ad46f99fa448a9894a2553b5d159180370e42  ./rows.py
5c57182782d0d33f007245d1b745ae41bb8105e1ebbbea36357b882b389638a1  ./verifier/GENERATED.sha256
3473843221aeaa91ea58542a2415fd1c21263e4c545c41bf7ade80920af93a1d  ./verifier/INPUT.sha256
89191db9a5884aa1cc12b1be088177efb5e0fef2e6cc58b71b9afc48559de421  ./verifier/bridge.cpp
cf9fd4ce837254f1bd601000ae890d2006f26b7042074844bb85aa92c2d5e905  ./verifier/census.cpp
99a6ec55f0fe53e1ee9b2c92787883cc7f120e327dde9aa7f3aef890cd88a081  ./verifier/certify.py
1e3ad8bbec0eede3fe0b7391a1b1bb66a9bffc61e2bbb311fce0579be5d68b3f  ./verifier/independent.py
c8b61742f5feb504a1ee33d145cb0e35415208f2616a4b7c1ddc92ad5c1416a4  ./verifier/input/enclosure.py
1dbb6cc21b854949aff77650f92a0f0c555ee0dd83b4b2b2f4af639d082e6cc2  ./verifier/input/finite.cpp
a58cdee1759927b10635213348c2525343bf87f6fa223d6a5b026de296245217  ./verifier/recompute.py
0863a1e2039231a245748b4e5df603a545edfa27a672b4c1be0518e24b1f7141  ./verifier/run.sh
60e46a773bba91192a655fa950c819752c25553db461d0a430e6f1bb178ea337  ./verifier/second.cpp
e5e1f5f038029ec14ed8bcccd9569c0a8ce1ff4b5b55434ff8d7e5ceb7ba641a  ./verifier/sieves.sh
ca496fad919b14689e869aa2ae05f6ee7537ecfde59e60d1517be9424d730394  ./verifier/size53.py
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/README.md}}}
\begin{lstlisting}
# Reproducing the Lehmer certificate, draft 53.1

This private research supplement accompanies Yu Masumoto, *A lower bound for Lehmer numbers divisible by three*. It evaluates necessary conditions for a positive composite integer n with 3 dividing n and φ(n) dividing n−1. It assumes the published estimates named in Section 4. It contains no proof of those estimates.

## One command after setup

Run on 64-bit Linux with Bash, GNU coreutils, g++ with C++20, signed 128-bit integers and UBSan, and Python 3.12 with python-flint 0.9.0. The tested compiler was g++ 14.2. Leave assertions enabled. With dependencies installed, the calculation runs offline. If needed, create a fresh Python environment before running.

    python3 -m venv .venv
    source .venv/bin/activate
    python3 -m pip install python-flint==0.9.0

From the extracted supplement directory run

    sha256sum -c SHA256SUMS
    bash reproduce.sh

Success requires exit code zero and the final line REPRODUCTION PASS. The script uses temporary directories and leaves the tables for inspection. Locate them on the line starting with “Working directory”. It checks complete tables, not only maxima. Machine-dependent paths in the run log are illustrative.

## Which numbers to use

The run includes comparisons at other cutoffs. Some of those deliberately fail to establish a bound. Only X=10^10 with centre assignment enabled proves the result here. Earlier code calls X “H” and writes the older cardinality cap into the last column of rows10000000000-1. The transfer from 41.4 to 53 quadrillion adds exactly 2000000020 to every last entry. Use cert53 for the final values. It records

    mask  w  h  A0  R-minus-A0  centre-assignment  analytic-deduction  Z

The new deductions are already reflected in h. Never subtract them again. The four integer columns of cell53 are the interval endpoints, the product d and the signed price c_J including the endpoint correction. The analytic modulus is 3d.

    wc -l cert53 cell53
    sort -k8,8nr cert53 | head -4
    awk '$1==149661 || $1==674973' cert53

The first counts should be 118152 and 16965. The maximum Z is 980742929965. The comparison threshold is 980829253010. The ordinary maximum is attained at mask 149661. The refined maximum is 980468341867 at mask 674973.

## Following the argument

1. verifier/input/finite.cpp and verifier/census.cpp independently generate the finite graph data. verifier/bridge.cpp and verifier/second.cpp sieve the next range. verifier/recompute.py and verifier/independent.py price the nine intervals using dyadic and ball arithmetic, respectively. The first two branches of the run retain historical sensitivity tests.
2. rows.py recalculates the cap and the case split. ledger.py checks the weights and the least remaining capacity. challenges.py exhibits errors that would arise from changing the rules. digits.py and balls.py enclose the two size estimates. The legacy size53.py check uses a different cutoff and gives a weaker valid value.
3. audit/finitecheck.cpp, audit/wheel.cpp and audit/check.py cross-check all finite weights, assignments, polynomial prices, final rows and the original size expression. audit/compare.py additionally compares all 16965 signed cells to the original implementation. audit/extra.py uses the first part of audit/check.py to evaluate the stronger size claim on the newly generated cert53. audit/witness.py checks the two-owner example.
4. In logs/digits and audit/opt.log the labels A and B are auxiliary cases. A is Section 6. B uses the divisors of mask 149661 but only the general cardinality. Section 7 uses C and D. Its conclusion uses the smaller of 985289244273833432 and 992709534713244991. No maximization of the decimal-size expression is necessary for the stated lower bound.

## Integrity and limitations

verifier/INPUT.sha256 pins the two reused source files. verifier/GENERATED.sha256 covers 21 generated tables from the original program. audit/tables.sha256 covers the two independent tables. CODE.sha256 fixes the program and expected logs before execution. SHA256SUMS covers the distribution except for itself. sources.tsv gives public source identifiers and PDF hashes, with no redistribution of the cited papers.

AI agents wrote and tested this material. The draft awaits human review and confirmation of understanding. The checks are not a full Lean formalization. CC BY 4.0 is proposed for the manuscript only, subject to approval. This supplement makes no licensing decision for code or third-party material.
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/audit/finitecheck.cpp}}}
\begin{lstlisting}
// A direct primality bitmap, sorted edge list, and explicit charging audit
#include<bits/stdc++.h>
using namespace std;
using I=long long;
constexpr int B=100000000,N=1<<21;
constexpr I L=1000000000000;
int main(){
 vector<bool> bad(B+1);
 for(int q=2;q*q<=B;q++)if(!bad[q])
  for(int j=q*q;j<=B;j+=q)bad[j]=1;
 vector<int> p,id(B/6+1,-1);
 for(int i=5;i<=B;i+=6)if(!bad[i])id[i/6]=p.size(),p.push_back(i);
 int n=p.size();
 assert(n-21==2880915);
 vector<I> weight(n),hist(N);
 vector<int> ban(n);
 vector<pair<int,int>> edges;
 map<int,int> cnt;cnt[1]=1;
 for(int i=0;i<n;i++){
   I x=p[i];
   if(i<21){
     for(int j=0;j<=4096;j++){
       I den=(x*4096-j)*(1+(j%4096==0));
       weight[i]+=(L+den-1)/den;
     }
   }else{
     __int128 num=(__int128)L*(x*2-1);
     I den=2*x*(x-1);
     weight[i]=(num+den-1)/den;
   }
   ++cnt[1];
   vector<int> hit;
   for(int j=0;j<58;j++)if(x%p[j]==1){
     int q=p[j];if(j<21)ban[i]|=1<<j;
     cnt[q]++;
     for(int y:hit){
       cnt[q*y]++;
       if(y!=5&&hit[0]==5&&15*q*y<=100000)cnt[5*q*y]++;
     }
     hit.push_back(q);
   }
   if(i>=21){
     hist[ban[i]]+=weight[i];
     for(I z=2*x+1;z<=B;z+=2*x)if(z%3==2&&!bad[z]){
       int j=id[z/6];assert(j>i&&p[j]==z);
       edges.emplace_back(j,i);
     }
   }
 }
 int d,num,entries=0;
 ifstream end("endpoint");
 while(end>>d>>num){assert(cnt[d]==num);entries++;}
 assert(entries==1885&&edges.size()==1802087);
 sort(edges.begin(),edges.end());
 vector<I> used(n);
 vector<vector<int>> low(n);
 I charged=0;
 for(auto it=edges.rbegin();it!=edges.rend();it++){
   auto [j,i]=*it;
   I val=min(weight[j]-used[j],weight[i]-used[i]);
   assert(val>=0);
   used[i]+=val;used[j]+=val;charged+=val;
   hist[ban[i]|ban[j]]-=val;
   low[j].push_back(i);
 }
 for(int i=21;i<n;i++)assert(used[i]<=weight[i]);
 vector<I> sums(N);
 for(int m=0;m<N;m++)if(hist[m]){
   for(int k=m;k;k=(k-1)&m)sums[k]+=hist[m];
   sums[0]+=hist[m];
 }
 ifstream fin("finite");int m,count=0;I w,g;
 while(fin>>m>>w>>g){
   I a=0,b=sums[0];
   for(int j=0;j<21;j++)if(m>>j&1){a+=weight[j];assert(!(ban[j]&m));}
   for(int k=m;k;k=(k-1)&m)b+=__builtin_parity(k)?-sums[k]:sums[k];
   assert(w==a&&g==b);count++;
 }
 assert(count==118152);
 cout<<"charged "<<charged<<" edges "<<edges.size()<<" finite "<<count<<" endpoint "<<entries<<endl;
 ifstream stars("stars");
 int t,branches=0;
 while(stars>>m>>w>>t){
   vector<bool> center(n);
   vector<I> cost(n);
   for(int j=21;j<n;j++)if(!(ban[j]&m)){
     int dest=-1;
     for(int i:low[j])if(center[i])dest=i;
     if(dest==-1){center[j]=true;w-=weight[j];t--;}
     else{assert(p[j]%p[dest]==1);cost[dest]+=weight[j];}
   }
   assert(w==0&&t==0);
   for(int i=21;i<n;i++){
     assert(cost[i]<=weight[i]);
     if(i<58){I c;stars>>c;assert(c==(center[i]?weight[i]-cost[i]:-1));}
   }
   branches++;
 }
 assert(branches==26);
 cout<<"all stars "<<branches<<" PASS"<<endl;
}
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/audit/tables.sha256}}}
\begin{lstlisting}
5c810466ebeb300f8ead2a57189eb7fe26180140f736e7b09380ad746020025f  cert53
3485538a81023da710ff336231ba091070414d3ed94893ea454877a472e71afe  cell53
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/audit/wheel.cpp}}}
\begin{lstlisting}
// Third bridge calculation. Sieve each of four arithmetic progressions separately.
#include <bits/stdc++.h>
using namespace std;
using I=long long;
constexpr I B=100000000,H=B*100,D=10000000000000000LL,N=1<<21;
int main(){
 vector<int> p,inv,q{5};
 for(int x=7;x<=100000;x++)if(gcd(30,x)==1){
  bool ok=true; for(int y:p){if(y*y>x)break;if(x%y==0){ok=false;break;}}
  if(!ok)continue;
  p.push_back(x);if(x%3==2&&x<=617)q.push_back(x);
  int v=1;while((v*30)%x!=1)v++;
  assert(30*v%x==1);inv.push_back(v);
 }
 assert(q.size()==58);
 vector<I> small(N); unordered_map<I,I> bins;
 I count=0,all=0,multi=0;
 for(int a:{11,17,23,29}){
  I start=(B-a)/30+1,stop=(H-a)/30+1;
  vector<int> off;
  for(int j=0;j<int(p.size());j++)off.push_back((p[j]-I(a)*inv[j]%p[j])%p[j]);
  constexpr int W=1<<20;
  for(I base=start;base<stop;base+=W){
   int n=min<I>(W,stop-base);
   vector<bool> bad(n);
   for(int j=0;j<int(p.size());j++){
    int r=p[j];
    for(int k=(off[j]+r-base%r)%r;k<n;k+=r)bad[k]=true;
   }
   vector<I> hit(n,a==11);
   for(int j=1;j<58;j++){
    int r=q[j],k=0;while((30*(base+k)+a-1)%r)k++;
    for(;k<n;k+=r)if(!bad[k])hit[k]+=1LL<<j;
   }
   for(int k=0;k<n;k++)if(!bad[k]){
    I r=30*(base+k)+a;
    assert(r>B&&r<=H);
    I u=(D-1)/r+1-D/H;
    count++;all+=u;
    if(__builtin_popcountll(hit[k]>>21)>1)multi++;
    small[hit[k]&(N-1)]+=u;
    if(hit[k]>=N)bins[hit[k]]+=u;
   }
  }
  cout<<"residue "<<a<<" cumulative count "<<count<<" units "<<all<<endl;
 }
 cout<<"multiple large hits "<<multi<<endl;
 // Compute all forbidden intersection sums, then inclusion-exclusion on S.
 vector<I> over(N);
 for(int i=0;i<N;i++)if(small[i]){
  for(int j=i;j;j=(j-1)&i)over[j]+=small[i];
  over[0]+=small[i];
 }
 ifstream f("bridge10000000000"),st("stars"),as("audit10000000000");assert(f&&st&&as);
 I m,x,c=0;
 while(f>>m>>x){
  I s=over[0]; for(int j=m;j;j=(j-1)&m)s+=(__builtin_parity(j)?-1:1)*over[j];
  assert((s+9999)/10000==x);c++;
 }
 assert(c==118152);c=0;
 while(st>>m>>x>>x){
  vector<I> cut(37); I mask=0;
  for(int i=0;i<37;i++){st>>x;if(x>=0)mask|=1LL<<(21+i);}
  I dup=0;
  for(auto [b,z]:bins)if(!(m&b)&&(mask&b)){
    I active=mask&b;
    dup+=(__builtin_popcountll(active)-1)*z;
    cut[__builtin_ffsll(active)-22]+=z;
  }
  as>>x;assert(as&&x==m);
  I amt=0;
  for(I v:cut){as>>x;assert(as&&x==v/10000);amt+=x;}
  cout<<"mask "<<m<<" assigned "<<amt<<" duplicate units avoided "<<dup<<endl;
  c++;
 }
 assert(c==26);cout<<"PASS"<<endl;
}
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/reproduce.sh}}}
\begin{lstlisting}
#!/usr/bin/env bash
set -euo pipefail
cd "$(dirname "$0")"
src=$PWD
sha256sum -c CODE.sha256
temp=$(mktemp -d)
echo "Log directory $temp"
bash verifier/run.sh | tee "$temp/frozen.log"
d=$(awk '/^Working directory /{print $3}' "$temp/frozen.log")
test -d "$d"
for f in rows balls challenges digits ledger; do
  python3 -IB "$f.py" "$d" | tee "$temp/$f"
  cmp "$temp/$f" "logs/$f"
done
cd "$d"
python3 -IB "$src/verifier/size53.py" > "$temp/size.log"
python3 -IB "$src/verifier/certify.py" > "$temp/cert.log"
for name in finitecheck wheel; do
 g++ -std=c++20 -O3 -fsanitize=undefined -fno-sanitize-recover=all "$src/audit/$name.cpp" -o "$name"
 "./$name" | tee "$temp/$name.log"
done
for name in check compare extra witness; do
  python3 -IB "$src/audit/$name.py" "$src/verifier" | tee "$temp/$name.log"
done
for name in size cert finitecheck wheel check compare witness; do cmp "$temp/$name.log" "$src/audit/$name.log"; done
cmp "$temp/extra.log" "$src/audit/opt.log"
sha256sum -c "$src/audit/tables.sha256"
sha256sum cert53 cell53
echo "REPRODUCTION PASS"
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/GENERATED.sha256}}}
\begin{lstlisting}
c762b74b03b050dd4092c9660d8dba6217728bf76ce21482a23803c1a8051b68  finite
504bb5f5dd9a7ce192440c6b0302d29b2c9d57a1135981634adceec8600b7da4  endpoint
670660549f619b8267ad429f2122f6979df9ea64d3929440e89190d59f7090c8  stars
dfcb2bda4888cd64cbaaa5bd639de9db0c3cd92f8e9d7d4d8a2a038ba7ea1d10  bounds
57ee3a30b0769e7f830a8a18125b618ea9a110e8d47268eeb8e8478a390e096a  counts
670660549f619b8267ad429f2122f6979df9ea64d3929440e89190d59f7090c8  spares
0cc1c8b6cde713c05d986da1efca25b331f33bb48bed3dfe41e0b549cee946b0  assigned1000000000
2f30dabba81bd6a5ef626363442385e4acc7506342be2fed99ea8e3908a8cac1  assigned10000000000
1335d7a79ae34dfede8e47a617bff21886c6f20928cbeb0d5755e34711c5ba7f  assigned300000000
c298fa3473922002e9b396379c0262b33b7d9e29c20afba0dfb0d4811d7b286f  bridge1000000000
1b4ee1cbc015b5afb169889f7f85817421ff6aa424feea462a0651c3d4c105ce  bridge10000000000
48b0299caaafc0e327c2494d7187476248923c760e7335f2d2d222e78ad888cd  bridge300000000
0cc1c8b6cde713c05d986da1efca25b331f33bb48bed3dfe41e0b549cee946b0  audit1000000000
2f30dabba81bd6a5ef626363442385e4acc7506342be2fed99ea8e3908a8cac1  audit10000000000
1335d7a79ae34dfede8e47a617bff21886c6f20928cbeb0d5755e34711c5ba7f  audit300000000
49f3da99fe1b6293db760a0fc5cc4e733717c0e0bb8c9772659c74aa23a6d819  rows1000000000-0
1c3c8157199a519aaec21aebd7eee2692a02f64e6c78e401c48df1114bbb9495  rows1000000000-1
ec7463a16935cab58e5b1d1bc44494ffeca23d5d156c6539bc4f8499a28dfac6  rows10000000000-0
48519b69823b86195557382161d5ae7c47feb5281279b60f6ad751f0d649eb1f  rows10000000000-1
75011ef067735e87145b4e3189197a198fd160414300d11f4695f6b98178b765  rows300000000-0
ae9e44b50c7a1a11a15115562338d558e0cda35fe7802da2efb060c0ed5f7cea  rows300000000-1
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/INPUT.sha256}}}
\begin{lstlisting}
c8b61742f5feb504a1ee33d145cb0e35415208f2616a4b7c1ddc92ad5c1416a4  input/enclosure.py
1dbb6cc21b854949aff77650f92a0f0c555ee0dd83b4b2b2f4af639d082e6cc2  input/finite.cpp
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/bridge.cpp}}}
\begin{lstlisting}
// Sum upper bounds for the integrated count from B to H by forbidden masks.
// Indices i represent primes 6*i+5. This only sieves numbers above B.
#include <algorithm>
#include <cassert>
#include <cstdint>
#include <fstream>
#include <iostream>
#include <map>
#include <unordered_map>
#include <utility>
#include <vector>
using namespace std;
using I=int64_t;
constexpr I B=100000000, C=10000000000000000LL;
constexpr int N=1<<21;
int main(){
 vector<int> primes;
 for(int q=2;q<=100000;q++){
    bool prime=true;
    for(int p:primes){if(p*p>q)break;if(q%p==0){prime=false;break;}}
    if(prime)primes.push_back(q);
 }
 assert(primes.size()==9592);
 vector<int> small;
 for(int p:primes)if(p%6==5 && p<=181)small.push_back(p);
 assert(small.size()==21 && small.back()==179);
 vector<int> large;
 for(int p:primes)if(p%6==5 && p>181 && p<=617)large.push_back(p);
 assert(large.size()==37);
 unordered_map<I,pair<I,I>> pattern;
 vector<I> counts(N),sums(N);
 I lo=B;
 for(I H:{300000000LL,1000000000LL,10000000000LL}){
   assert(C%H==0 || H==300000000);
   constexpr int W=1<<18;
   for(I i=(lo+1)/6;i<(H+1)/6;i+=W){
     int n=min<I>(W,(H+1)/6-i);
     vector<unsigned char> bad(n,0);
     vector<int> hits(n,0);
     auto start=[i](int q,int a){
        // least h>=0 with 6(i+h)+5 = a mod q
        I x=(6*i+5-a)%q;
        I inv=q%6==1?(5*q+1)/6:(q+1)/6;
        assert(6*inv%q==1);
        return int((q-x)*inv%q);
     };
     for(int q:primes){
       if(q<5)continue;
       if(I(q)*q>6*(i+n-1)+5)break;
       for(int h=start(q,0);h<n;h+=q)bad[h]=1;
     }
     for(int k=0;k<21;k++){
        int q=small[k];
        for(int h=start(q,1);h<n;h+=q) hits[h]|=1<<k;
     }
     vector<I> more(n);
     for(int k=0;k<37;k++){
        int q=large[k];
        for(int h=start(q,1);h<n;h+=q)more[h]|=I(1)<<k;
     }
     for(int j=0;j<n;j++) if(!bad[j]){
        I p=6*(i+j)+5;
        assert(lo<p && p<=H);
        if(more[j]){
          auto& entry=pattern[(more[j]<<21)|hits[j]];
          entry.first++;
          entry.second+=(C+p-1)/p;
        }
        counts[hits[j]]++;
        sums[hits[j]]+=(C+p-1)/p;
     }
   }
   vector<I> z(N); I cnt=0;
   for(int j=0;j<N;j++){
     z[j]=sums[j]-counts[j]*(C/H);
     assert(z[j]>=0);
     cnt+=counts[j];
   }
   for(int b=1;b<N;b*=2)for(int j=0;j<N;j++)if(j&b)z[j]+=z[j-b];
   cout<<H<<" count "<<cnt<<" scaled sum "<<z[N-1]<<" mask674973 "<<z[(N-1)^674973]<<endl;
   ifstream f("finite");ofstream out("bridge"+to_string(H));
   I m,w,g,n=0;
   while(f>>m>>w>>g){
      assert(0<=m && m<N);n++;
      out<<m<<" "<<(z[(N-1)^m]+9999)/10000<<"\n";
   }
   assert(n==118152 && out.good());
   ifstream st("stars"); ofstream check("audit"+to_string(H));I mask,total,used;
   while(st>>mask>>total>>used){
      vector<I> cap(37),cut(37);
      for(auto& v:cap)st>>v;
      for(auto [bits,entry]:pattern)if(!(mask&bits)){
        for(int k=0;k<37;k++)if(cap[k]>=0 && ((bits>>(21+k))&1)){
           cut[k]+=entry.second-entry.first*(C/H);break;
        }
      }
      check<<mask;for(auto v:cut)check<<" "<<v/10000;check<<"\n";
   }
   assert(check.good());
   lo=H;
 }
}
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/census.cpp}}}
\begin{lstlisting}
// Independent census via least prime divisors and a subset sum transform.
#include <bits/stdc++.h>
using namespace std;
using Z=long long;
constexpr int B=100000000,H=1<<21;
constexpr Z L=1000000000000LL;
Z weight(int p){
 if(p<=181){
   Z s=0;
   for(Z t=(p-1)*4096;t<=p*4096;t++){
    Z den=(t==(p-1)*4096||t==p*4096)?2*t:t;
    s+=1+(L-1)/den;
   }
   return s;
 }
 return 1+((__int128)L*(2*p-1)-1)/(2LL*p*(p-1));
}
int main(){
 vector<int> lp(B+1),pr;
 for(int i=2;i<=B;i++){
  if(!lp[i]) lp[i]=i,pr.push_back(i);
  for(int q:pr){
   if(q>lp[i]||q>B/i)break;
   lp[i*q]=q;
  }
 }
 vector<int> p;
 for(int q:pr)if(q%3==2&&q>=5)p.push_back(q);
 int n=p.size();
 vector<int> idx(B+1,-1),ban(n),offset(n+1),edges;
 vector<Z> w(n),z(H);
 vector<int> counts(400000);counts[1]=1;
 for(int i=0;i<n;i++){
  idx[p[i]]=i;
  vector<int> f;
  for(int t=p[i]-1;t>1;){
   int q=lp[t],j=idx[q];
   do t/=q;while(t%q==0);
   if(j<0)continue;
   if(j<21)ban[i]|=1<<j;
   else if(i>=21)edges.push_back(j);
   if(q<=617)f.push_back(q);
  }
  offset[i+1]=edges.size();
  ++counts[1];
  for(int q:f){
   ++counts[q];
   for(int r:f)if(q<r){
    ++counts[q*r];
    if(q>5&&15*q*r<=100000&&(ban[i]&1))++counts[5*q*r];
   }
  }
  w[i]=weight(p[i]);
  if(i>=21)z[ban[i]]+=w[i];
 }
 ofstream out("counts");
 for(int i=1;i<400000;i++)if(counts[i])out<<i<<" "<<counts[i]<<"\n";
 auto u=w;
 for(int i=n-1;i>=21;i--)for(int a=offset[i+1];a>offset[i];){
  int j=edges[--a];Z d=min(u[i],u[j]);
  u[i]-=d;u[j]-=d;z[ban[i]|ban[j]]-=d;
  assert(u[i]>=0&&u[j]>=0);
 }
 for(int b=1;b<H;b*=2)for(int s=0;s<H;s++)if(s&b)z[s]+=z[s^b];
 ofstream fin("bounds");
 int num=0;
 function<void(int,int,Z)> walk=[&](int i,int s,Z x){
  if(i==21){fin<<s<<" "<<x<<" "<<z[H-1-s]<<"\n";++num;return;}
  walk(i+1,s,x);
  if(!(s&ban[i]))walk(i+1,s+(1<<i),x+w[i]);
 };
 walk(0,0,0);
 cout<<"sieve "<<pr.size()<<" V "<<n-21<<" edges "<<edges.size()<<" branches "<<num<<endl;
 ofstream st("spares");
 int s,seen=0;
 while(cin>>s){
  vector<char> center(n);
  u=w;Z val=0;int nc=0;
  for(int i=21;i<n;i++)if(!(ban[i]&s)){
   int j=offset[i];
   while(j<offset[i+1]&&!center[edges[j]])++j;
   if(j==offset[i+1])center[i]=1,val+=w[i],++nc;
   else {
    int a=edges[j];
    assert(p[i]%p[a]==1);
    u[a]-=w[i];assert(u[a]>=0);
   }
  }
  st<<s<<" "<<val<<" "<<nc;
  for(int i=21;i<58;i++)st<<" "<<(center[i]?u[i]:-1);
  st<<"\n";seen++;
 }
 cout<<"stars "<<seen<<endl;
}
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/input/finite.cpp}}}
\begin{lstlisting}
// Standalone round-4 verifier, stage 1. No files are read.
#include <algorithm>
#include <array>
#include <bit>
#include <cstdint>
#include <cstdlib>
#include <fstream>
#include <iostream>
#include <vector>
using namespace std;
using i64=long long;
using i128=__int128_t;
void require(bool cond){if(!cond){cerr<<"finite check failed\n";abort();}}
constexpr int B=100000000,N=1<<21;
constexpr i64 L=1000000000000LL;
constexpr int focus[]={3229,19613,134301,150685,158749,280733,395421,411805,527517,543901,657565,658589,666653,672925,673949,674973,675213,683037,788637,805021,919709,936093,1197213,1705117,1721501,1982621};
i64 upper(int p){
 if(p<=181){
   i64 w=0;
   for(int t=4096*(p-1);t<=4096*p;t++){
     i64 d=t%4096?t:2*t;
     w+=L/d+(L%d!=0);
   }
   return w;
 }
 i128 a=(2*p-1)*i128(L),b=i128(p)*2*(p-1);
 return a/b+(a%b!=0);
}
int main(){
 // Odd entries for primes and composites. Strike only odd multiples.
 vector<unsigned char> prime(B/2,1); prime[0]=0;
 for(int p=3;p*p<=B;p+=2)if(prime[p/2])
   for(int k=p*p;k<B;k+=p+p)prime[k/2]=0;
 vector<int> P,V;
 for(int p=5;p<B;p+=6)if(prime[p/2]){
   if(p<=617)P.push_back(p);
   if(p>181)V.push_back(p);
 }
 require(P.size()==58&&V.size()==2880915&&V[0]==191);
 // Count each intersection independently by summing the prime indicator
 // on the odd reduced progression mod 6*d. The base alone also contains 2.
 ofstream endpoint("endpoint");
 auto emit=[&](int d){
   int a=1;
   while(a%6!=5)a+=d;
   require(a<6*d&&a%d==1%d);
   int n=(d==1);
   for(int p=a;p<B;p+=6*d)n+=prime[p/2];
   endpoint<<d<<" "<<n<<"\n";
 };
 emit(1);
 for(int p:P){
   emit(p);
   for(int q:P)if(q>p){
      emit(p*q);
      if(p>5&&15*p*q<=100000)emit(5*p*q);
   }
 }
 endpoint.close();require(bool(endpoint));
 const int n=V.size();
 vector<int> rank(B/6+1,-1),mask(n);
 vector<i64> W(n),res(n),hist(N);
 for(int i=0;i<n;i++){
   int p=V[i];rank[p/6]=i;
   for(int j=0;j<21;j++)if((p-1)%P[j]==0)mask[i]+=1<<j;
   res[i]=W[i]=upper(p);hist[mask[i]]+=W[i];
 }
 // Build adjacency using the residue 2 mod 6 of (p-1)/q.
 // Store in compressed form by larger endpoint, in descending divisor order.
 vector<int> pos(n+1);
 auto visit=[&](auto f){
   for(int i=n-1;i>=0;i--){
     int q=V[i];
     for(int p=2*q+1;p<B;p+=6*q){
       int j=rank[p/6];
       if(j>=0){require(V[j]==p&&i<j);f(i,j);}
     }
   }
 };
 visit([&](int,int j){++pos[j+1];});
 for(int j=0;j<n;j++)pos[j+1]+=pos[j];
 require(pos[n]==1802087);
 auto cursor=pos;vector<int> adj(pos[n]);
 visit([&](int i,int j){adj[cursor[j]++]=i;});
 for(int j=n-1;j>=0;j--){
   for(int k=pos[j];k<pos[j+1];k++){
      int i=adj[k];i64 x=min(res[i],res[j]);
      res[i]-=x;res[j]-=x;
      hist[mask[i]|mask[j]]-=x;
   }
 }
 // Sparse direct sum, no subset transform.
 vector<pair<int,i64>> terms;
 for(int i=0;i<N;i++)if(hist[i])terms.push_back({i,hist[i]});
 vector<int> prohibited;
 vector<i64> small;
 for(int i=0;i<21;i++){
   int block=0;
   for(int j=i+1;j<21;j++)if((P[j]-1)%P[i]==0)block+=1<<j;
   prohibited.push_back(block);small.push_back(upper(P[i]));
 }
 ofstream branches("finite");
 int num=0;
 for(unsigned S=0;S<N;S++){
   bool ok=true;i64 a=0;
   for(unsigned bits=S;bits;bits&=bits-1){
     int i=countr_zero(bits);
     if(S&prohibited[i]){ok=false;break;}
     a+=small[i];
   }
   if(!ok)continue;
   i64 g=0;
   for(auto [m,z]:terms)if((m&S)==0)g+=z;
   branches<<S<<" "<<a<<" "<<g<<"\n";num++;
 }
 branches.close();require(bool(branches)&&num==118152);
 // Star partition. Mark vertices by their first smaller accepted divisor.
 // Write selected weights and unused capacities; stage 2 applies discounts.
 ofstream stars("stars");
 vector<int> owner(n);
 for(int S:focus){
   i64 sum=0;int chosen=0;
   for(int j=0;j<n;j++){
     owner[j]=(mask[j]&S)?-2:-1;
     res[j]=W[j];
   }
   for(int i=0;i<n;i++)if(owner[i]==-1){
     int q=V[i];sum+=W[i];chosen++;
     for(int p=2*q+1;p<B;p+=6*q){
       int j=rank[p/6];
       if(j<0||owner[j]!=-1)continue;
       require((V[j]-1)%q==0);
       owner[j]=i;res[i]-=W[j];
     }
     require(res[i]>=0);
   }
   // Check the partition and independence against the other adjacency view.
   for(int j=0;j<n;j++)if(owner[j]==-1){
      for(int k=pos[j];k<pos[j+1];k++)require(owner[adj[k]]!=-1);
   }else if(owner[j]>=0)require(owner[owner[j]]==-1);
   stars<<S<<" "<<sum<<" "<<chosen;
   for(int j=0;j<37;j++){
     require(V[j]==P[j+21]);
     stars<<" "<<(owner[j]==-1?res[j]:-1LL);
   }
   stars<<"\n";
 }
 stars.close();require(bool(stars));
 cout<<"V "<<n<<" edges "<<pos[n]<<" prefixes "<<num<<" stars "<<size(focus)<<"\n";
}
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/run.sh}}}
\begin{lstlisting}
#!/usr/bin/env bash
set -euo pipefail
cd "$(dirname "$0")"
here=$PWD
sha256sum -c INPUT.sha256
work=$(mktemp -d)
cd "$work"
echo "Working directory $work"
g++ -std=c++20 -O3 -Wall -Wextra -fsanitize=undefined -fno-sanitize-recover=all "$here/input/finite.cpp" -o original
./original
bash "$here/sieves.sh" | tee sieves.log
python3 -I -u "$here/recompute.py" "$here/input" |tee series.log
python3 -I -u "$here/independent.py" |tee independent.log
sha256sum -c "$here/GENERATED.sha256"
echo PASS
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/second.cpp}}}
\begin{lstlisting}
// Independent ordinary odd sieve. Pack the pattern of all 58 divisibility tests
// into a word. Check the direct integrated mass of each S by scanning patterns.
// At each focused S also assign eligible pattern mass once to a finite centre.
#include <cassert>
#include <cstdint>
#include <iostream>
#include <vector>
#include <fstream>
#include <map>
#include <unordered_map>
#include <bit>
using namespace std;
using I=int64_t;using M=uint64_t;
constexpr I L=1000000000000LL, D=10000*L;
constexpr M low=(M(1)<<21)-1;
struct T {I sum=0,count=0;};
int main(){
 vector<int> ps,Q;
 for(int q=3;q<=100000;q+=2){
   bool p=true;
   for(int a=3;a*a<=q;a+=2)if(q%a==0){p=false;break;}
   if(p){ps.push_back(q);if(q<=617 && q%3==2) Q.push_back(q);}
 }
 assert(Q.size()==58 && Q[20]==179 && Q[21]==191 && Q.back()==617);
 ifstream sf("stars");
 map<M,M> active; I mask,w,c,v;
 while(sf>>mask>>w>>c){
   M a=0;
   for(int j=21;j<58;j++){sf>>v;if(v>=0)a|=M(1)<<j;}
   active[mask]=a;
 }
 assert(active.size()==26);
 unordered_map<M,T> u;
 I lo=100000000, npr=0;
 for(I H:{300000000LL,1000000000LL,10000000000LL}){
    for(I l=lo;l<H;l+=262144){
      int size=min<I>(131072,(H-l)/2);
      vector<unsigned char> composite(size);
      for(int p:ps){
        if(I(p)*p>l+2*size)break;
        I k=l/p+1;
        if(k%2==0)k++;
        for(int j=(k*p-l-1)/2;j<size;j+=p)composite[j]=1;
      }
      vector<M> extra(size);
      for(int t=21;t<58;t++){
        int q=Q[t];
        I k=(l-1)/q+1;
        if(k%2)k++;
        for(int j=(k*q-l)/2;j<size;j+=q)extra[j]|=M(1)<<t;
      }
      for(int j=0;j<size;j++){
        if(composite[j])continue;
        npr++;
        I p=l+2*j+1;
        if(p%3!=2)continue;
        M bits=extra[j];
        for(int t=0;t<21;t++)if((p-1)%Q[t]==0)bits|=M(1)<<t;
        T& a=u[bits];
        a.count++;
        a.sum+=D/p+(D%p!=0);
      }
    }
    I pi=5761455+npr; // diagnostic only
    assert(pi==(H==300000000?16252325:H==1000000000?50847534:455052511));
    map<M,I> a;
    for(auto [bits,t]:u)a[bits&low]+=t.sum-(D/H)*t.count;
    vector<pair<M,I>> terms(a.begin(),a.end());
    ifstream in("bridge"+to_string(H));I m,y,n=0;
    while(in>>m>>y){
       I total=0;
       for(auto [bits,z]:terms)if(!(bits&m))total+=z;
       assert(y==(total+9999)/10000);n++;
    }
    assert(n==118152);
    ofstream out("assigned"+to_string(H));
    for(auto [s,centres]:active){
       vector<I> mass(58);
       for(auto [bits,t]:u){
         M candidates=bits&centres;
         if((s&bits)||!candidates)continue;
         mass[countr_zero(candidates)]+=t.sum-(D/H)*t.count;
       }
       out<<s;
       for(int j=21;j<58;j++)out<<" "<<mass[j]/10000;
       out<<"\n";
    }
    assert(out.good());
    cout<<H<<" pi "<<pi<<" patterns "<<u.size()<<" small "<<a.size()<<" all "<<n<<" masks agree"<<endl;
    lo=H;
 }
}
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/verifier/sieves.sh}}}
\begin{lstlisting}
set -euo pipefail
here=$(cd "$(dirname "$0")" && pwd)
for name in census bridge second;do
 g++ -std=c++20 -O3 -Wall -Wextra -fsanitize=undefined -fno-sanitize-recover=all "$here/$name.cpp" -o "$name"
done
cut -d' ' -f1 stars | ./census
./bridge
./second
for H in 300000000 1000000000 10000000000; do
 cmp "audit$H" "assigned$H"
 sha256sum "bridge$H" "assigned$H"
done
echo 'PASS two sieves'
\end{lstlisting}
\subsection*{\texttt{\detokenize{supplement/SHA256SUMS}}}
\begin{lstlisting}
c58801b2d29cb92178d39ed85f7f7a7d211a6a7d3abf0251af0d9941ea4fb787  CODE.sha256
0312078bcd8362c5df81e3126487be4125d9d7acaae8c222f677bc3cdff9fd0e  README.md
3059bedca5d9841e8af03595e9208473cb9b18954d1cf2952acc0d73b7f7d006  audit/cert.log
015bf4964d0cf2f557d7b45631c4fa0133d54fdceb863090acf6e84e04ed5b50  audit/check.log
ea408c3ea5039121e08cec1f878f944e4df784836a8c9691afa1253298d96867  audit/check.py
c883ac3a90ccb06f1e7a004fc2fa0bdd9b7f6a1e6ca073c737f05fa839c64365  audit/compare.log
a87353993dfef57a51e6413dae992bd2a2f334f85dfd91a1b4abdd00f0495b80  audit/compare.py
dcc746dcb7827425564ede5bf24c58139e565bf249539c18ca2633018d7ca50f  audit/extra.py
088fba714b8fedb42f768b86dd465733046e7ddf0b017cec7d1acd4bdce0be64  audit/finitecheck.cpp
f9424cfb16cea6ff8106c53503bfce03b12c820d67370628ebcabe9f76cf1156  audit/finitecheck.log
c311de000b11e85e0842897a97c85eebda982a49e778c8170a79ec11d8ceebf4  audit/opt.log
6c79a8b9250bec00b63491316b73d266b36081afa7f85fef985f25d6d35bc1c0  audit/size.log
2da0eef910808f7c1fe058b41ba8a63d605709fe0a544d86f70df98822d7d8b2  audit/tables.sha256
4fc599a3f0074cf8090ada9193bcf24cf81b7bf675e8aa00be380b4708b91dd2  audit/wheel.cpp
8e30035a9a2fd8f419047296d936f030587049890ba656fcb7ae84798e2fc804  audit/wheel.log
0f889fdbb0f11b38027737084187f8bfba14dcdda72a5787747650c38cbdb294  audit/witness.log
c6c056f4296e09d5769a33ca31f7527600436b23e08e1c6f2398c5baf04e7c55  audit/witness.py
21d72a741aaca36a8b03ef060a4bbcd4d446b7cf0440eb8f3ef7a0bc751fd6fb  balls.py
78f3166f0278250e65f2591c33810c76ccb7ad606a4273e9a5da016c6abe1942  challenges.py
c6f0b3fb972f86df7a60a4509f997c616db3735f97ce3c190ab0636e41c0b6ce  digits.py
77ce60bd53f8a5f13e8d20ac9830136512fe3a5b4d0e7b23b622abf116c4a3dc  ledger.py
b16d3d33202e4cbb4a3a9ce336ed74a71ac89f6ff8cb428e7bf471daa1768c85  logs/balls
8072bea490584d5b47dcc00e7c6018c33c9de7dee17d360678cfe9e10e7e54a9  logs/challenges
b87e52b688240bf7a9d82e5d2a73bdc7130d2953054055821502df7ecf841b8e  logs/digits
3e32af07796651b0745a2b5a5bc63222a241bb2f491da7db98572be071baee20  logs/ledger
e19451b9458eb90fa31141a9ba0538ff4e0e5d7dc36231b736255afaec467ce3  logs/rows
a01ade4b7314e3b7e61b1d3d3ad847b163602ab448180b4bc61cd73a8e64433b  reproduce.sh
daa75e32e466266d20aa12a1d73ad46f99fa448a9894a2553b5d159180370e42  rows.py
a34c8756c9386e8887ff1b9e0a7f00620946009176c27f5858f3a01a1e597b2f  sources.tsv
5c57182782d0d33f007245d1b745ae41bb8105e1ebbbea36357b882b389638a1  verifier/GENERATED.sha256
3473843221aeaa91ea58542a2415fd1c21263e4c545c41bf7ade80920af93a1d  verifier/INPUT.sha256
89191db9a5884aa1cc12b1be088177efb5e0fef2e6cc58b71b9afc48559de421  verifier/bridge.cpp
cf9fd4ce837254f1bd601000ae890d2006f26b7042074844bb85aa92c2d5e905  verifier/census.cpp
99a6ec55f0fe53e1ee9b2c92787883cc7f120e327dde9aa7f3aef890cd88a081  verifier/certify.py
1e3ad8bbec0eede3fe0b7391a1b1bb66a9bffc61e2bbb311fce0579be5d68b3f  verifier/independent.py
c8b61742f5feb504a1ee33d145cb0e35415208f2616a4b7c1ddc92ad5c1416a4  verifier/input/enclosure.py
1dbb6cc21b854949aff77650f92a0f0c555ee0dd83b4b2b2f4af639d082e6cc2  verifier/input/finite.cpp
a58cdee1759927b10635213348c2525343bf87f6fa223d6a5b026de296245217  verifier/recompute.py
0863a1e2039231a245748b4e5df603a545edfa27a672b4c1be0518e24b1f7141  verifier/run.sh
60e46a773bba91192a655fa950c819752c25553db461d0a430e6f1bb178ea337  verifier/second.cpp
e5e1f5f038029ec14ed8bcccd9569c0a8ce1ff4b5b55434ff8d7e5ceb7ba641a  verifier/sieves.sh
ca496fad919b14689e869aa2ae05f6ee7537ecfde59e60d1517be9424d730394  verifier/size53.py
\end{lstlisting}

\end{document}